\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{185478}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={The second largest product},pdfauthor={Jaden Wong},pdfsubject={Distinct positive parts with fixed sum and length}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Integer partitions}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries The second largest product\par}
\vspace{.55em}
\noindent{\Large Distinct positive parts with fixed sum and length\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A17}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Among partitions of a fixed integer into a prescribed number of distinct positive parts, we find the second largest distinct product and its multiplicity by comparing at most three candidates. The candidates are unit transfers at the endpoints of two consecutive runs. We also identify the first-order size of the relative loss on each residue class as the total grows.
\end{abstract}
\section{An exclusion constraint}
Suppose that a rectangular box has $k$ distinct positive integer side lengths and a fixed sum $n$ of those lengths. How much volume is lost if the best shape is unavailable? Coordinate permutations will be identified. Maximizing a product over partitions into distinct parts without fixing the length is a related problem recorded in \cite{ref}. Here the number of parts is fixed throughout and a second product must be strictly smaller.

For example, at $k=3$ and $n=12$ the maximizing list is $(3,4,5)$ with product 60. The next is $(2,4,6)$ with product 48. A unit transfer from the first to the second entry of the best list gives a duplicate length, which explains the need to keep track of the endpoints of runs.

Write $a_1<\cdots<a_k$ and put $u_i=a_i-i$. Then $u$ is weakly increasing and nonnegative. Assume $k\ge2$ and set
\[
 t=n-\binom{k+1}{2}=kq+r,\qquad 0\le r<k.
\]
There are no solutions for negative $t$ and just one for $t=0,1$. Take $t\ge2$ below. At least two lists exist by using the excesses $(t)$ or $(1,t-1)$ padded on the left with zeros.

\section{Shortening the search}
\begin{thm}
The unique maximum $P$ is the product of the entries
\[
 a_i=i+q+\mathbf1_{\{i>k-r\}} .
\]
Split this list into maximal runs of consecutive integers. Choose the first position $i$ of a run and the last position $j$ of the same or a later run, requiring $i<j$ and $a_i>1$. The second product is
\[
 P-\min_{i,j}\frac{P}{a_i a_j}(a_j-a_i+1).
\]
Its multiplicity is the number of minimizing pairs.
\end{thm}
\begin{proof}
If the extreme excesses differ by at least two, increase the last occurrence of the minimum excess and decrease the first occurrence of the maximum excess. The resulting excesses are still nonnegative and ordered. If the affected lengths are $x<y$ the change in their product is $y-x-1>0$. Repeating must stop because the feasible set is finite. At termination all excesses differ by at most one. Their sum determines them uniquely and gives the displayed maximizer.

Now start at any list attaining the second product. A single improving step must reach the maximum since no product lies strictly between. Reverse that step. Decreasing a length is possible only at the start of a run and increasing one only at its end. These conditions suffice because the two changes move apart, and the positivity check excludes zero. The loss is obtained by subtracting $(a_i-1)(a_j+1)$ from $a_i a_j$ and multiplying by the other entries. Distinct pairs give different ordered lists. This proves both the minimum rule and the assertion about ties.
\end{proof}
There are at most two runs, hence at most three candidate pairs. With one run the only choice uses the two extremes. With two runs the cross-run transfer always uses the global extremes. When $q=0$ it is forbidden, leaving the upper run of length $r=t\ge2$.

\section{Scale of the gap}
Fix $k$ and $r$, and let $q$ grow. Write $M$ for the second product. Each candidate relative loss is
\[
 \frac{a_j-a_i+1}{(q+\alpha)(q+\beta)}
\]
with $\alpha,\beta$ fixed by the choice of endpoints. Within one run the numerator is its length. Across the two runs it is $k+1$. Thus if a run has at least two entries, the shortest such run gives the leading constant in $q^2(1-M/P)$. If two eligible runs have the same length, the upper one has the larger denominator and gives a strictly smaller loss. If both runs are singletons the cross transfer is the only one and the constant is three. This proves eventual uniqueness for each fixed residue class, without requiring the same candidate to win at all small sums.

The tables cover excesses two through 27. The displayed pair is one attaining the second product. When several pairs work the program chooses the lexicographically last pair. A gap is an absolute volume difference, while each table footer divides by the maximizing volume before comparing sums.

\lead{Verification.}
The attached \texttt{anc/check.py} regenerates the numerical tables using the Python standard library. For every row a recursive enumeration of weakly increasing excess lists independently checks both products and the second multiplicity. Lean 4.19.0 checked the gain identity and positivity twice. The main arguments and numerical tables are outside the formalization. OpenAI Codex generated the mathematics, manuscript and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{3 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
8&12&10&2&2&3&1\\
9&24&15&9&1&3&1\\
10&30&20&10&1&2&1\\
11&40&36&4&2&3&1\\
12&60&48&12&1&3&1\\
13&72&60&12&1&2&1\\
14&90&84&6&2&3&1\\
15&120&105&15&1&3&1\\
16&140&126&14&1&2&1\\
17&168&160&8&2&3&1\\
18&210&192&18&1&3&1\\
19&240&224&16&1&2&1\\
20&280&270&10&2&3&1\\
21&336&315&21&1&3&1\\
22&378&360&18&1&2&1\\
23&432&420&12&2&3&1\\
24&504&480&24&1&3&1\\
25&560&540&20&1&2&1\\
26&630&616&14&2&3&1\\
27&720&693&27&1&3&1\\
28&792&770&22&1&2&1\\
29&880&864&16&2&3&1\\
30&990&960&30&1&3&1\\
31&1080&1056&24&1&2&1\\
32&1188&1170&18&2&3&1\\
33&1320&1287&33&1&3&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.015152$ at sum 32.
\clearpage\subsection*{4 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
12&40&36&4&3&4&1\\
13&60&48&12&2&4&1\\
14&120&72&48&1&4&1\\
15&144&90&54&1&3&1\\
16&180&168&12&3&4&1\\
17&240&210&30&2&4&1\\
18&360&280&80&1&4&1\\
19&420&336&84&1&3&1\\
20&504&480&24&3&4&1\\
21&630&576&54&2&4&1\\
22&840&720&120&1&4&1\\
23&960&840&120&1&3&1\\
24&1120&1080&40&3&4&1\\
25&1344&1260&84&2&4&1\\
26&1680&1512&168&1&4&1\\
27&1890&1728&162&1&3&1\\
28&2160&2100&60&3&4&1\\
29&2520&2400&120&2&4&1\\
30&3024&2800&224&1&4&1\\
31&3360&3150&210&1&3&1\\
32&3780&3696&84&3&4&1\\
33&4320&4158&162&2&4&1\\
34&5040&4752&288&1&4&1\\
35&5544&5280&264&1&3&1\\
36&6160&6048&112&3&4&1\\
37&6930&6720&210&2&4&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.018182$ at sum 36.
\clearpage\subsection*{5 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
17&180&168&12&4&5&1\\
18&240&210&30&3&5&1\\
19&360&280&80&2&5&1\\
20&720&420&300&1&5&1\\
21&840&504&336&1&4&1\\
22&1008&960&48&4&5&1\\
23&1260&1152&108&3&5&1\\
24&1680&1440&240&2&5&1\\
25&2520&1920&600&1&5&1\\
26&2880&2240&640&1&4&1\\
27&3360&3240&120&4&5&1\\
28&4032&3780&252&3&5&1\\
29&5040&4536&504&2&5&1\\
30&6720&5670&1050&1&5&1\\
31&7560&6480&1080&1&4&1\\
32&8640&8400&240&4&5&1\\
33&10080&9600&480&3&5&1\\
34&12096&11200&896&2&5&1\\
35&15120&13440&1680&1&5&1\\
36&16800&15120&1680&1&4&1\\
37&18900&18480&420&4&5&1\\
38&21600&20790&810&3&5&1\\
39&25200&23760&1440&2&5&1\\
40&30240&27720&2520&1&5&1\\
41&33264&30800&2464&1&4&1\\
42&36960&36288&672&4&5&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.018182$ at sum 42.
\clearpage\subsection*{6 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
23&1008&960&48&5&6&1\\
24&1260&1152&108&4&6&1\\
25&1680&1440&240&3&6&1\\
26&2520&1920&600&2&6&1\\
27&5040&2880&2160&1&6&1\\
28&5760&3360&2400&1&5&1\\
29&6720&6480&240&5&6&1\\
30&8064&7560&504&4&6&1\\
31&10080&9072&1008&3&6&1\\
32&13440&11340&2100&2&6&1\\
33&20160&15120&5040&1&6&1\\
34&22680&17280&5400&1&5&1\\
35&25920&25200&720&5&6&1\\
36&30240&28800&1440&4&6&1\\
37&36288&33600&2688&3&6&1\\
38&45360&40320&5040&2&6&1\\
39&60480&50400&10080&1&6&1\\
40&67200&56700&10500&1&5&1\\
41&75600&73920&1680&5&6&1\\
42&86400&83160&3240&4&6&1\\
43&100800&95040&5760&3&6&1\\
44&120960&110880&10080&2&6&1\\
45&151200&133056&18144&1&6&1\\
46&166320&147840&18480&1&5&1\\
47&184800&181440&3360&5&6&1\\
48&207900&201600&6300&4&6&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.018182$ at sum 47.
\clearpage\subsection*{7 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
30&6720&6480&240&6&7&1\\
31&8064&7560&504&5&7&1\\
32&10080&9072&1008&4&7&1\\
33&13440&11340&2100&3&7&1\\
34&20160&15120&5040&2&7&1\\
35&40320&22680&17640&1&7&1\\
36&45360&25920&19440&1&6&1\\
37&51840&50400&1440&6&7&1\\
38&60480&57600&2880&5&7&1\\
39&72576&67200&5376&4&7&1\\
40&90720&80640&10080&3&7&1\\
41&120960&100800&20160&2&7&1\\
42&181440&134400&47040&1&7&1\\
43&201600&151200&50400&1&6&1\\
44&226800&221760&5040&6&7&1\\
45&259200&249480&9720&5&7&1\\
46&302400&285120&17280&4&7&1\\
47&362880&332640&30240&3&7&1\\
48&453600&399168&54432&2&7&1\\
49&604800&498960&105840&1&7&1\\
50&665280&554400&110880&1&6&1\\
51&739200&725760&13440&6&7&1\\
52&831600&806400&25200&5&7&1\\
53&950400&907200&43200&4&7&1\\
54&1108800&1036800&72000&3&7&1\\
55&1330560&1209600&120960&2&7&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.018182$ at sum 51.
\clearpage\subsection*{8 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
38&51840&50400&1440&7&8&1\\
39&60480&57600&2880&6&8&1\\
40&72576&67200&5376&5&8&1\\
41&90720&80640&10080&4&8&1\\
42&120960&100800&20160&3&8&1\\
43&181440&134400&47040&2&8&1\\
44&362880&201600&161280&1&8&1\\
45&403200&226800&176400&1&7&1\\
46&453600&443520&10080&7&8&1\\
47&518400&498960&19440&6&8&1\\
48&604800&570240&34560&5&8&1\\
49&725760&665280&60480&4&8&1\\
50&907200&798336&108864&3&8&1\\
51&1209600&997920&211680&2&8&1\\
52&1814400&1330560&483840&1&8&1\\
53&1995840&1478400&517440&1&7&1\\
54&2217600&2177280&40320&7&8&1\\
55&2494800&2419200&75600&6&8&1\\
56&2851200&2721600&129600&5&8&1\\
57&3326400&3110400&216000&4&8&1\\
58&3991680&3628800&362880&3&8&1\\
59&4989600&4354560&635040&2&8&1\\
60&6652800&5443200&1209600&1&8&1\\
61&7257600&5987520&1270080&1&7&1\\
62&7983360&7862400&120960&7&8&1\\
63&8870400&8648640&221760&6&8&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.015152$ at sum 62.
\clearpage\subsection*{9 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
47&453600&443520&10080&8&9&1\\
48&518400&498960&19440&7&9&1\\
49&604800&570240&34560&6&9&1\\
50&725760&665280&60480&5&9&1\\
51&907200&798336&108864&4&9&1\\
52&1209600&997920&211680&3&9&1\\
53&1814400&1330560&483840&2&9&1\\
54&3628800&1995840&1632960&1&9&1\\
55&3991680&2217600&1774080&1&8&1\\
56&4435200&4354560&80640&8&9&1\\
57&4989600&4838400&151200&7&9&1\\
58&5702400&5443200&259200&6&9&1\\
59&6652800&6220800&432000&5&9&1\\
60&7983360&7257600&725760&4&9&1\\
61&9979200&8709120&1270080&3&9&1\\
62&13305600&10886400&2419200&2&9&1\\
63&19958400&14515200&5443200&1&9&1\\
64&21772800&15966720&5806080&1&8&1\\
65&23950080&23587200&362880&8&9&1\\
66&26611200&25945920&665280&7&9&1\\
67&29937600&28828800&1108800&6&9&1\\
68&34214400&32432400&1782000&5&9&1\\
69&39916800&37065600&2851200&4&9&1\\
70&47900160&43243200&4656960&3&9&1\\
71&59875200&51891840&7983360&2&9&1\\
72&79833600&64864800&14968800&1&9&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.015152$ at sum 65.
\clearpage\subsection*{10 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
57&4435200&4354560&80640&9&10&1\\
58&4989600&4838400&151200&8&10&1\\
59&5702400&5443200&259200&7&10&1\\
60&6652800&6220800&432000&6&10&1\\
61&7983360&7257600&725760&5&10&1\\
62&9979200&8709120&1270080&4&10&1\\
63&13305600&10886400&2419200&3&10&1\\
64&19958400&14515200&5443200&2&10&1\\
65&39916800&21772800&18144000&1&10&1\\
66&43545600&23950080&19595520&1&9&1\\
67&47900160&47174400&725760&9&10&1\\
68&53222400&51891840&1330560&8&10&1\\
69&59875200&57657600&2217600&7&10&1\\
70&68428800&64864800&3564000&6&10&1\\
71&79833600&74131200&5702400&5&10&1\\
72&95800320&86486400&9313920&4&10&1\\
73&119750400&103783680&15966720&3&10&1\\
74&159667200&129729600&29937600&2&10&1\\
75&239500800&172972800&66528000&1&10&1\\
76&259459200&188697600&70761600&1&9&1\\
77&283046400&279417600&3628800&9&10&1\\
78&311351040&304819200&6531840&8&10&1\\
79&345945600&335301120&10644480&7&10&1\\
80&389188800&372556800&16632000&6&10&1\\
81&444787200&419126400&25660800&5&10&1\\
82&518918400&479001600&39916800&4&10&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.012821$ at sum 77.
\clearpage\subsection*{11 distinct parts}
The witness lowers entry $i$ and raises entry $j$ of the unique maximum. Positions start at one. Ties count all runners-up.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$n$&maximum&second&gap&$i$&$j$&ties\\\midrule
68&47900160&47174400&725760&10&11&1\\
69&53222400&51891840&1330560&9&11&1\\
70&59875200&57657600&2217600&8&11&1\\
71&68428800&64864800&3564000&7&11&1\\
72&79833600&74131200&5702400&6&11&1\\
73&95800320&86486400&9313920&5&11&1\\
74&119750400&103783680&15966720&4&11&1\\
75&159667200&129729600&29937600&3&11&1\\
76&239500800&172972800&66528000&2&11&1\\
77&479001600&259459200&219542400&1&11&1\\
78&518918400&283046400&235872000&1&10&1\\
79&566092800&558835200&7257600&10&11&1\\
80&622702080&609638400&13063680&9&11&1\\
81&691891200&670602240&21288960&8&11&1\\
82&778377600&745113600&33264000&7&11&1\\
83&889574400&838252800&51321600&6&11&1\\
84&1037836800&958003200&79833600&5&11&1\\
85&1245404160&1117670400&127733760&4&11&1\\
86&1556755200&1341204480&215550720&3&11&1\\
87&2075673600&1676505600&399168000&2&11&1\\
88&3113510400&2235340800&878169600&1&11&1\\
89&3353011200&2421619200&931392000&1&10&1\\
90&3632428800&3592512000&39916800&10&11&1\\
91&3962649600&3891888000&70761600&9&11&1\\
92&4358914560&4245696000&113218560&8&11&1\\
93&4843238400&4670265600&172972800&7&11&1\\
\bottomrule\end{tabular}\end{center}
\lead{Small gaps.} The smallest relative loss among these rows is $0.010989$ at sum 90.

\end{document}